\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{microtype}
\usepackage[numbers,square]{natbib}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\BC}{BC}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\EP}{EP}
\newcommand{\U}{\mathrm{U}}

\hypersetup{pdftitle={A graded version of Prasad's conjecture}}
\title{A graded version of Prasad's Conjecture}
\author{Rui Chen}
\email{chen12011997@gmail.com}
\numberwithin{equation}{section}

\begin{document}

\begin{abstract}
We formulate a graded version of Prasad's conjecture for irreducible tempered representations of $\GL_n(E)$, where $E/F$ is a quadratic extension of $p$-adic fields. We study the degree-zero part and Euler--Poincar\'e specializations of this conjecture based on two results of Beuzart--Plessis.
\end{abstract}

\maketitle 

\tableofcontents

\section*{Introduction}

The relative Langlands program studies representations through their restrictions to spherical subgroups, in parallel with the spectral theory of homogeneous spaces. Locally, a basic question for a pair $(G,H)$ is to determine which irreducible representations of $G$ admit an $H$-invariant linear form and to compute the dimension of the space of such forms. 

In the Galois setting, Prasad \cite{PrasadRelative} relates distinction and its multiplicities to fibers of maps between spaces of Langlands parameters, refined by their multiplicities and component-group data. One of the motivating examples is the pair $(\GL_n(E),\U(V)(F))$, where $E/F$ is quadratic and $V$ is a Hermitian space. For this pair, invariant forms connect the representation theory of $\GL_n(E)$ with quadratic base change. For tempered representations, multiplicities can exceed one. Feigon--Lapid--Offen \cite[Theorem~0.2]{Offen} established lower of these multiplicities which were subsequently shown to be sharp for generic representations by Beuzart--Plessis \cite[Theorem~5.2.2]{Beuzart2}.

The study of higher Ext groups in branching problems was initiated by Prasad~\cite{Prasad1}. In the context of spherical varieties, Wan formulated a conjectural geometric formula for the Euler--Poincar\'e pairing in~\cite{Wan1}. Related results on Ext-distinction for $p$-adic symmetric spaces were obtained by Yang in~\cite{yang2023}. 

In this paper, we propose a graded refinement of Prasad conjecture for irreducible tempered representations of $\GL_n(E)$, with $E/F$ a quadratic extension of $p$-adic fields of characteristic zero. For a nondegenerate $n$-dimensional Hermitian space $V$, put $H_V=\U(V)(F)$ and consider $\pi$ as a smooth representation of $H_V$ by restriction. The degree-zero multiplicity is $m_V(\pi)=\dim_{\mathbb C}\Hom_{H_V}(\pi,\mathbb C)$. We package the higher Ext's in the series
\[ P_{\pi,V}(t)=\sum_{i\geq 0}\dim_{\mathbb C}\Ext^i_{H_V}(\pi,\mathbb C)t^i, \]
where $\Ext$ is taken in the category of smooth representations of $H_V$, thus $P_{\pi,V}(0)=m_V(\pi)$.

Let $\phi$ be the Langlands parameter of $\pi$ and let $c$ denote conjugation by the nontrivial element of $\operatorname{Gal}(E/F)$. When $\phi^c\simeq\phi$, decompose $\phi$ into conjugation-invariant irreducible summands and pairs $\tau\oplus\tau^c$ with $\tau^c\not\simeq\tau$, counting repetitions. Let $s$ be the number of such pairs. The conjecture formulated below predicts, for each $V$,
\[ P_{\pi,V}(t)=m_V(\pi)(1+t)^s. \]
If $\phi^c\not\simeq\phi$, it predicts the vanishing of all these Ext groups. In particular, in the invariant case the dimension in degree $i$ is predicted to be $\binom{s}{i}m_V(\pi)$. 

Two specializations place the prediction in context. At $t=0$ one recovers the ordinary multiplicities, whose sum over Hermitian spaces is compared below with the degree of quadratic base change. At $t=-1$ the series gives the Euler--Poincar\'e pairing: the conjecture predicts zero when $s>0$ and $m_V(\pi)$ when $s=0$. The calculation in the latter case is approached using the Euler-Poincar\'e Formula~\ref{eq:EP} and an induction identity, together with the discrete-series multiplicity formula of Beuzart--Plessis \cite{Beuzart1}.

In the first section we state our conjecture precisely. In the second section, we consider the degree-zero case of our conjecture and we will consider the Euler-Poincare specialization in the third section.

\section{Statement of the conjecture} 

Let $E/F$ be a quadratic extension of $p$-adic local fields of characteristic $0$. Let $\pi$ be an irreducible tempered representation of $\GL_n(E)$, $n\geq 1$.
For a nondegenerate Hermitian space $V$ of dimension $n$ over $E$, put
$H_V=U(V)(F)$ and write
\[
\begin{aligned}
  m_V(\pi) &= \dim_{\mathbb C}\Hom_{H_V}(\pi,\mathbb C), \\
  P_{\pi,V}(t) &= \sum_{i\geq 0}
    \dim_{\mathbb C}\Ext^i_{H_V}(\pi,\mathbb C)t^i,\ \ \ P_{\pi}(t)=\sum_{[V]} P_{\pi,V}(t).
\end{aligned}
\]
We take $\Ext$ in the category of smooth representations of $H_V$ and $[V]$ runs over the two isometry classes of $n$-dimensional nondegenerate Hermitian spaces over $E$ with respect to $E/F$. 

Since $(\GL_n(E),\U(V)(F))$ is a symmetric pair, the finite-dimensionality of $\Ext^i_{H_V}(\pi,\mathbb C)$ for all $i\geq 0$ follows from the work of Aizenbud--Sayag \cite[Theorem~3.1]{Sayag}.

Moreover, by the finite cohomological dimension of the category of smooth representations of $H_V$ (see \cite[Proposition~2.9]{Prasad1}), we have
\[
  \Ext^i_{H_V}(\pi,\mathbb C)=0
  \qquad\text{for } i>i_W(V),
\]
where $i_W(V)$ denotes the Witt index of $V$. Consequently, $P_{\pi,V}(t)$ is a well-defined polynomial with nonnegative integer coefficients.

Let $\phi$ be the Langlands parameter of $\pi$, regarded as a representation
of $W_E\times\SL_2(\mathbb C)$. Let's take $c\in \text{Gal}(E/F)$, it acts as conjugation on the Weil group factor hence on the Langlands parameter $\phi$. If $\phi^c\simeq\phi$, we can write
\[
  \phi\simeq
  \bigoplus_{i=1}^{r}\phi_i
  \;\oplus\;
  \bigoplus_{j=1}^{s}(\tau_j\oplus\tau_j^c),
\]
where $\phi_i,\tau_j$ are irreducible representations of $W_{E}\times SL_{2}(\mathbb{C})$ satisfying  
\[
  \phi_i^c\cong \phi_i,
  \qquad
  \tau_j^c\not\ncong\tau_j.
\]
All summands are counted with multiplicity. 

\begin{conjecture}
If $\phi^c\not\simeq\phi$, then
\[
  \Ext^i_{H_V}(\pi,\mathbb C)=0
\]
for every $V$ and every $i\geq 0$.
If $\phi^c\simeq\phi$, then for each $V$ one has
\[
\begin{aligned}
  P_{\pi,V}(t) &= m_V(\pi)(1+t)^s, \\
  \dim_{\mathbb C}\Ext^i_{H_V}(\pi,\mathbb C)
    &= \binom{s}{i}m_V(\pi).
\end{aligned}
\]
\end{conjecture}

\section{Degree zero multiplicities}  

Let $E/F$ be a quadratic extension of $p$-adic local fields of characteristic $0$. Let $\pi$ be an irreducible tempered representation of $\GL_n(E)$, $n\geq 1$. For a nondegenerate Hermitian space $V$ of dimension $n$ over $E$, put $H_V=U(V)(F)$. 

For $\pi$ with Langlands parameter $\phi$ and $\phi^{c}=\phi$, we may write
\[
  \pi=\delta_1\times\cdots\times\delta_r
       \times\prod_{j=1}^{s}\bigl(\rho_j\times \rho_j^c\bigr).
\]
Throughout this paper, $\times$ denotes normalized parabolic induction in the sense of Bernstein--Zelevinsky. Here
\[
  \delta_i^c\cong\delta_i,
  \qquad
  \rho_j^c\ncong\rho_j.
\]

We have 
\[   P_{\pi,V}(0)=\text{dim}\ \text{Hom}_{H_{V}}(\pi,\mathbb{C})  \] 
by definition. 

Consider the quadratic base change map
\[
  \BC\colon\Irr(\GL_n(F))
  \longrightarrow\Irr(\GL_n(E)).
\]
Following \cite[Sections~5.1--5.2]{Beuzart2},
we regard $\BC$ as a finite morphism of
algebraic varieties and denote by $\deg\BC(\pi)$
the length of the scheme-theoretic fiber over $\pi$.
In particular, the points in the fiber are counted
with their algebraic multiplicities.

Let
\[
  \pi\simeq\sigma_1\times\cdots\times\sigma_k
\]
be an irreducible tempered representation of $\GL_n(E)$,
where each $\sigma_i$ is an irreducible
square-integrable representation of $\GL_{n_i}(E)$.
By \cite[(5.2.1)]{Beuzart2}, we have
\[
  \deg\BC(\pi)=
  \begin{cases}
    2^{\#\{i:\sigma_i^c\simeq\sigma_i\}},
      & \pi^c\simeq\pi,\\
    0, & \pi^c\not\simeq\pi.
  \end{cases}
\]
So $\deg\BC(\pi)=2^r$ in our case.

By \cite[Theorem~5.2.2]{Beuzart2}, we have 
\[
  m_V(\pi)=
  \begin{cases}
    \displaystyle\left\lceil\frac{\deg\BC(\pi)}{2}\right\rceil,
      & \U(V)\text{ quasi-split},\\[12pt]
    \displaystyle\left\lfloor\frac{\deg\BC(\pi)}{2}\right\rfloor,
      & \U(V)\text{ non quasi-split}.
  \end{cases}
\]

\vspace{1.2em}
\textbf{1.}\quad $r>0$.
\[
  m_V(\pi)=2^{r-1}\qquad\text{for each }V,
\]
so
\[
  P_\pi(0)=2^{r-1}+2^{r-1}=2^r.
\]

\vspace{1.2em}
\textbf{2.}\quad $r=0$, we have $\deg\BC(\pi)=1$.

Since
\[
  m_V(\pi)=
  \begin{cases}
    1, & U(V)\ \text{quasi-split},\\[5pt]
    0, & \text{otherwise},
  \end{cases}
\]
hence
\[
  P_\pi(0)=1+0=1=2^0.
\]

\section{Euler--Poincar\'e formula}

Let $E/F$ be a quadratic extension of $p$-adic local fields of characteristic $0$. Let $\pi$ be an irreducible tempered representation of $\GL_n(E)$, $n\geq 1$. For a nondegenerate Hermitian space $V$ of dimension $n$ over $E$, put $H_V=U(V)(F)$. 

Let
\[
  \pi\simeq\sigma_1\times\cdots\times\sigma_k
\]
be an irreducible tempered representation of $\GL_n(E)$,
where each $\sigma_i$ is an irreducible
square-integrable representation of $\GL_{n_i}(E)$.

The specialization of our conjecture at $t=-1$
predicts that
\[
  \EP_{H_V}(\pi,\mathbb C)
  =\sum_{i\geq0}(-1)^i
  \dim_{\mathbb C}\Ext^i_{H_V}(\pi,\mathbb C)
  =
  \begin{cases}
    2^{k-1},
    & \sigma_i^c\simeq\sigma_i
      \text{ for all }i,\\
    0, & \text{otherwise}.
  \end{cases}
\]

Following \cite[Sections~1.1 and~5.1]{Beuzart1},
define
\[
 I_V(\pi)=
 \int_{\Gamma_{\mathrm{ell}}(H_V)}
 D^{H_V}(x)\Theta_\pi(x)\,dx.
\]
Here $\Gamma_{\mathrm{ell}}(H_V)$ denotes the set
of regular elliptic conjugacy classes in $H_V$,
equipped with the measure specified in
\cite[Section~5.1]{Beuzart1},
$D^{H_V}$ is the Weyl discriminant, and
$\Theta_\pi$ is the Harish-Chandra character of $\pi$.

For every irreducible discrete-series representation
$\sigma$ of $\GL_n(E)$, Beuzart-Plessis
\cite[Theorem~5.1.1]{Beuzart1} proves that
\[
  m_V(\sigma)=I_V(\sigma)
\]

For an irreducible tempered representation $\pi$
of $\GL_n(E)$, we consider the following
conjectural Euler--Poincar\'e formula:
\begin{equation}\label{eq:EP}
  \EP_{H_V}(\pi,\mathbb C)=I_V(\pi).
\end{equation}

We will explain how the Euler--Poincar\'e formula and the induction formula \eqref{eq:induction} below would imply the predicted specialization of our conjecture at $t=-1$.

\begin{lemma}
Suppose
\[
 \pi=\pi_1\times\pi_2,\qquad
 \pi_i\in\Irr(\GL_{n_i}),\qquad n_1+n_2=n.
\]
We have 
\begin{equation}
 I_V(\pi_1\times\pi_2)
 =\sum_{\substack{V\simeq V_1\perp V_2\\ \dim V_i=n_i}}
       I_{V_1}(\pi_1)I_{V_2}(\pi_2).
 \tag{*}\label{eq:induction}
\end{equation}
The sum is over all the ordered Hermitian space decompositions.
\end{lemma}

\begin{proof}

For a nondegenerate Hermitian space $W$, write
$G_W=\mathrm{GL}_E(W)$ and $H_W=\mathrm U(W)(F)$.
For a finite-length smooth representation $\rho$ of $G_W$ and a
regular semisimple element $t\in H_W$, we introduce the notation
\[
  \Phi_{W,\rho}(t):=D^{H_W}(t)\Theta_\rho(t).
\]
Put $\pi=\pi_1\times\pi_2$. With the measure on elliptic conjugacy
classes specified by Beuzart-Plessis \cite[\S\S\,1.1 and 5.1]{Beuzart1},
we have
\[
  I_V(\pi)
  =\sum_{[T]}\frac{1}{|\mathcal W_V(T)|}
      \int_{T(F)}\Phi_{V,\pi}(t)\,dt .
\]
We use the following conventions.
\begin{itemize}
  \item $[T]$ runs over the $H_V$-conjugacy classes of elliptic
        maximal $F$-tori in $\mathrm U(V)$.
  \item $\mathcal W_V(T)=N_{H_V}(T)/T(F)$ is the rational Weyl group.
  \item The Haar measure $dt$ on $T(F)$ satisfies
        $\operatorname{vol}(T(F),dt)=1$.
\end{itemize}

Fix such a torus $T$ and take $t\in T(F)$ regular in $H_V$. Define
\[
  \mathcal D_T=
  \left\{(W_1,W_2)\ \middle|\
  \begin{array}{l}
    V=W_1\perp W_2,\quad \dim_E W_i=n_i,\\
    W_i\text{ is }T\text{-stable for }i=1,2
  \end{array}
  \right\}.
\]

Since $\mathrm U(V)$ becomes a general linear group over $E$, the
element $t$ is regular semisimple in $G_V$ as well. Write its
characteristic polynomial as
\[
  P_t(X)=f_1(X)\cdots f_\ell(X),
\]
where the $f_j\in E[X]$ are pairwise distinct monic irreducible
polynomials. Thus we have the decomposition
\[
  V=V^{(1)}\oplus\cdots\oplus V^{(\ell)},\qquad
  V^{(j)}=\ker f_j(t).
\]
The $V^{(j)}$ are pairwise nonisomorphic simple $E[t]$-modules.
Consequently, every $t$-stable $E$-subspace $W\subseteq V$ corresponds
to a unique subset $J\subseteq\{1,\ldots,\ell\}$. The subspace $W$
and its unique $t$-stable complement $W'$ are given by
\[
  W=\bigoplus_{j\in J}V^{(j)},\qquad
  W'=\bigoplus_{j\notin J}V^{(j)}.
\]

Since $T$ commutes with $t$, it preserves each $\ker f_j(t)$.
It follows that a subspace is $t$-stable if and only if it is
$T$-stable. In particular, $\mathcal D_T$ is finite.

Suppose that $V=W_1\oplus W_2$ is a decomposition into $T$-stable
subspaces. We claim that $W_1$ is nondegenerate. Otherwise its radical
$R=W_1\cap W_1^\perp$ would be a nonzero $T$-stable totally isotropic
subspace. Its stabilizer
\[
  P_R=\operatorname{Stab}_{\mathrm U(V)}(R)
\]
would be a proper $F$-parabolic subgroup of $\mathrm U(V)$ containing $T$, contrary to the ellipticity of $T$. Thus $V=W_1\perp W_1^\perp$. Since $W_1^\perp$ is $t$-stable, uniqueness of the complement gives $W_2=W_1^\perp$.

Choose an $E$-basis of $V$ and put
\[
  G=\mathrm{GL}_n(E),\qquad
  G_i=\mathrm{GL}_{n_i}(E),\qquad M=G_1\times G_2.
\]
Let $P$ be the standard parabolic subgroup of $G$ with Levi factor $M$.
With the convention that $\operatorname{Ind}$ denotes normalized
parabolic induction, we have
\[
  \pi_1\times\pi_2=\operatorname{Ind}_P^G(\pi_1\boxtimes\pi_2).
\]
The character formula of van Dijk \cite[Theorem~3]{van1} gives
\[
  D^G(t)^{1/2}\Theta_{\pi_1\times\pi_2}(t)
  =\sum_{[(t_1,t_2)]_M}
    D^{G_1}(t_1)^{1/2}\Theta_{\pi_1}(t_1)\,
    D^{G_2}(t_2)^{1/2}\Theta_{\pi_2}(t_2).
\]
The sum runs over the $M$-conjugacy classes of elements of $M$ that
are $G$-conjugate to $t$. 

For each such decomposition write $t_i=t|_{W_i}$. By
\cite[\S\,5.1]{Beuzart1}, we have
\[
  D^{H_V}(t)=D^{G_V}(t)^{1/2},\qquad
  D^{H_{W_i}}(t_i)=D^{G_{W_i}}(t_i)^{1/2}.
\]
Substituting these identities into the character formula gives
\[
  D^{H_V}(t)\Theta_{\pi_1\times\pi_2}(t)
  =\sum_{(W_1,W_2)\in\mathcal D_T}
     D^{H_{W_1}}(t_1)\Theta_{\pi_1}(t_1)\,
     D^{H_{W_2}}(t_2)\Theta_{\pi_2}(t_2),
\]
and hence
\[
  \Phi_{V,\pi_1\times\pi_2}(t)
  =\sum_{(W_1,W_2)\in\mathcal D_T}
     \Phi_{W_1,\pi_1}(t_1)\Phi_{W_2,\pi_2}(t_2).
\]

Fix $D=(W_1,W_2)\in\mathcal D_T$ and let $T_i$ be the image of $T$
in $\mathrm U(W_i)$. Since $T\subseteq T_1\times T_2\subseteq
\mathrm U(V)$, maximality gives $T=T_1\times T_2$ and each $T_i$
is maximal in $\mathrm U(W_i)$. The center of $\mathrm U(V)$ is
anisotropic, so $T$ and both its factors are anisotropic.
Thus each $T_i$ is elliptic.

The group $\mathcal W_V(T)$ acts on $\mathcal D_T$ by
\[
  w\cdot(W_1,W_2)=(\dot w W_1,\dot w W_2),
  \qquad \dot w\in N_{H_V}(T)
\]
for any representative $\dot w$ of $w$. This action is well defined
because $T(F)$ preserves both summands. An isometry preserving the
ordered decomposition is block diagonal, so
\[
  \operatorname{Stab}_{\mathcal W_V(T)}(D)
   =\mathcal W_{W_1}(T_1)\times\mathcal W_{W_2}(T_2).
\]
Conjugation by a representative in $N_{H_V}(T)$ preserves the
normalized Haar measure on $T(F)$. Thus the integrals associated
with decompositions in the same orbit are equal. The weight of
the orbit of $D$ is therefore
\[
  \frac{|\mathcal W_V(T)\cdot D|}{|\mathcal W_V(T)|}
  =\frac{1}{|\mathcal W_{W_1}(T_1)|\,|\mathcal W_{W_2}(T_2)|}.
\]

We obtain
\begin{align*}
 I_V(\pi_1\times\pi_2)
 &=\sum_{[T]}\frac{1}{|\mathcal W_V(T)|}
   \sum_{(W_1,W_2)\in\mathcal D_T}
   \int_{T(F)}
   \Phi_{W_1,\pi_1}(t_1)\Phi_{W_2,\pi_2}(t_2)\,dt\\
 &=\sum_{[V_1],[V_2]}^{*}\ \sum_{[T_1],[T_2]}
   \frac{1}{|\mathcal W_{V_1}(T_1)|\,|\mathcal W_{V_2}(T_2)|}\\
 &\qquad{}\times
   \int_{T_1(F)\times T_2(F)}
   \Phi_{V_1,\pi_1}(t_1)\Phi_{V_2,\pi_2}(t_2)\,dt_1\,dt_2\\
 &=\sum_{\substack{[V_1],[V_2]\\ V_1\perp V_2\simeq V\\
                    \dim_E V_i=n_i}}
   I_{V_1}(\pi_1)I_{V_2}(\pi_2).\qedhere
\end{align*}
\end{proof}

Using \eqref{eq:induction} repeatedly, we get:
\[
 I_V(\pi)
 =\sum_{V\simeq V_1\perp\cdots\perp V_k}
      \prod_{i=1}^{k}I_{V_i}(\sigma_i).
\]
For any discrete series $\sigma$, we have
\[
 \begin{aligned}
 I_W(\sigma)
 &=\int_{\Gamma_{\mathrm{ell}}(H_W)}
       D^{H_W}(x)\Theta_\sigma(x)\,dx\\
 &=\dim\Hom_{H_W}(\sigma,\mathbb C)\\
 &=\mathbf{1}_{\sigma^c\simeq\sigma}.
 \end{aligned}
\]

We get:
\[
 I_V(\pi)
 =\sum_{V\simeq V_1\perp\cdots\perp V_k}
      \prod_{i=1}^{k}\mathbf{1}_{\sigma_i^c\simeq\sigma_i}.
\]
here $\sigma_{i}\in \text{Irr}(\GL_{n_{i}}(E))$. 

\medskip
\textbf{Case 1: there exists $\sigma^{c}_{i}\ncong \sigma_{i}$.}
Then $I_{V_{i}}(\sigma_{i})=0$, hence 
\[
 I_V(\pi)=0.
\]

\medskip
\textbf{Case 2: for all $i$, $\sigma^{c}_{i}\cong \sigma_{i}$.} We get
\[
 I_V(\pi)
 =\#\bigl\{(V_1,\ldots,V_k):
            V\simeq V_1\perp\cdots\perp V_k\bigr\}.
\]
Hermitian space $V_i$ is classified by
\[
 \det V_i\in F^\times/N_{E/F}(E^\times)
           \simeq\mathbb Z/2\mathbb Z.
\]
From
\[
 \prod_{i=1}^{r}\det V_i=\det V,
\]
we get $2^{k-1}$ such choices of $V_{i}$, and hence
\[
 I_V(\pi)=2^{k-1}.
\]

\begin{theorem}
Suppose that the EP Formula~\eqref{eq:EP} holds. The specialization of our conjecture to $t=-1$ is true:
\[
  \EP_{H_V}(\pi,\mathbb C)
  =\sum_{i\geq0}(-1)^i
  \dim_{\mathbb C}\Ext^i_{H_V}(\pi,\mathbb C)
  =
  \begin{cases}
    2^{k-1},
    & \sigma_i^c\simeq\sigma_i
      \text{ for all }i,\\
    0, & \text{otherwise}.
  \end{cases}
\]
\end{theorem}

\begin{proof} 

Combining \cite[Theorem~5.1.1]{Beuzart1} and
\cite[Corollary~13.5]{Offen}, we obtain
\[
  I_W(\sigma)
  = \dim_{\mathbb C}\Hom_{H_W}(\sigma,\mathbb C)
  = \mathbf{1}_{\sigma^c\simeq\sigma}
\]
for every irreducible discrete-series representation
$\sigma$ of $\GL_m(E)$ and every nondegenerate
Hermitian space $W$ of dimension $m$ over $E$.

Assuming the Euler--Poincar\'e formula~\eqref{eq:EP} we obtain
\[
\begin{aligned}
 P_{\pi,V}(-1)
 &= \EP_{H_V}(\pi,\mathbb C)\\
 &= I_V(\pi)\\
 &= \sum_{\substack{V\simeq V_1\perp\cdots\perp V_k\\
                     \dim_E V_i=n_i}}
    \prod_{i=1}^{k} I_{V_i}(\sigma_i)\\
 &= \sum_{\substack{V\simeq V_1\perp\cdots\perp V_k\\
                     \dim_E V_i=n_i}}
    \prod_{i=1}^{k}\mathbf{1}_{\sigma_i^c\simeq\sigma_i}\\
 &= \begin{cases}
    2^{k-1}, & \text{if $\sigma_i^c\simeq\sigma_i$
                        for all $i$},\\
    0, & \text{otherwise}.
    \end{cases}
\end{aligned}
\]

\end{proof}

\section*{Declaration of generative AI use}
The Conjecture is obtained via the examples that I discussed with Chatgpt Astra, and the first draft was human written. Chatgpt Astra was used to revise the structure and \LaTeX\ source of this note. ChatGPT was also used to draft the introduction.

\bibliographystyle{alpha}
\bibliography{reference}

@article {Beuzart1,
    AUTHOR = {Beuzart-Plessis, Rapha\"el},
     TITLE = {On distinguished square-integrable representations for
              {G}alois pairs and a conjecture of {P}rasad},
   JOURNAL = {Invent. Math.},
  FJOURNAL = {Inventiones Mathematicae},
    VOLUME = {214},
      YEAR = {2018},
    NUMBER = {1},
     PAGES = {437--521},
      ISSN = {0020-9910,1432-1297},
   MRCLASS = {22E50 (11F85)},
  MRNUMBER = {3858402},
MRREVIEWER = {Gergely\ Z\'abr\'adi},
       DOI = {10.1007/s00222-018-0807-z},
       URL = {https://doi.org/10.1007/s00222-018-0807-z},
}

@article {Beuzart2,
    AUTHOR = {Beuzart-Plessis, Rapha\"el},
     TITLE = {Multiplicities and {P}lancherel formula for the space of
              nondegenerate {H}ermitian matrices},
   JOURNAL = {J. Number Theory},
  FJOURNAL = {Journal of Number Theory},
    VOLUME = {230},
      YEAR = {2022},
     PAGES = {5--63},
      ISSN = {0022-314X,1096-1658},
   MRCLASS = {22E50 (11F72 22E35)},
  MRNUMBER = {4327948},
MRREVIEWER = {Anton\ Deitmar},
       DOI = {10.1016/j.jnt.2021.06.001},
       URL = {https://doi.org/10.1016/j.jnt.2021.06.001},
}

@misc{PrasadRelative,
  author = {Prasad, Dipendra},
    title = {A {``relative''} local {Langlands} correspondence},
      year = {2015},
        howpublished = {arXiv:1512.04347}
        }

@article {Offen,
    AUTHOR = {Feigon, Brooke and Lapid, Erez and Offen, Omer},
     TITLE = {On representations distinguished by unitary groups},
   JOURNAL = {Publ. Math. Inst. Hautes \'Etudes Sci.},
  FJOURNAL = {Publications Math\'ematiques. Institut de Hautes \'Etudes
              Scientifiques},
    VOLUME = {115},
      YEAR = {2012},
     PAGES = {185--323},
      ISSN = {0073-8301,1618-1913},
   MRCLASS = {22E55 (11F03)},
  MRNUMBER = {2930996},
MRREVIEWER = {Neven\ Grbac},
       DOI = {10.1007/s10240-012-0040-z},
       URL = {https://doi.org/10.1007/s10240-012-0040-z},
}

@inproceedings {Prasad1,
    AUTHOR = {Prasad, Dipendra},
     TITLE = {Ext-analogues of branching laws},
 BOOKTITLE = {Proceedings of the {I}nternational {C}ongress of
              {M}athematicians---{R}io de {J}aneiro 2018. {V}ol. {II}.
              {I}nvited lectures},
     PAGES = {1367--1392},
 PUBLISHER = {World Sci. Publ., Hackensack, NJ},
      YEAR = {2018},
      ISBN = {978-981-3272-91-0; 978-981-3272-87-3},
   MRCLASS = {11F70 (22E55)},
  MRNUMBER = {3966813},
MRREVIEWER = {Micha\l\ Zydor},
}

@article {Wan1,
    AUTHOR = {Wan, Chen},
     TITLE = {On a multiplicity formula for spherical varieties},
   JOURNAL = {J. Eur. Math. Soc. (JEMS)},
  FJOURNAL = {Journal of the European Mathematical Society (JEMS)},
    VOLUME = {24},
      YEAR = {2022},
    NUMBER = {10},
     PAGES = {3629--3678},
      ISSN = {1435-9855,1435-9863},
   MRCLASS = {22E50},
  MRNUMBER = {4432908},
MRREVIEWER = {Wen-Wei\ Li},
       DOI = {10.4171/jems/1172},
       URL = {https://doi.org/10.4171/jems/1172},
}

@misc{yang2023,
      title={Ext-distinction for $p$-adic symmetric spaces}, 
      author={Chang Yang},
      year={2023},
      eprint={2312.10974},
      archivePrefix={arXiv},
      primaryClass={math.RT},
      url={https://arxiv.org/abs/2312.10974}, 
}

@article {Sayag,
    AUTHOR = {Aizenbud, Avraham and Sayag, Eitan},
     TITLE = {Homological multiplicities in representation theory of
              {$p$}-adic groups},
   JOURNAL = {Math. Z.},
  FJOURNAL = {Mathematische Zeitschrift},
    VOLUME = {294},
      YEAR = {2020},
    NUMBER = {1-2},
     PAGES = {451--469},
      ISSN = {0025-5874,1432-1823},
   MRCLASS = {22E45 (20G25)},
  MRNUMBER = {4054816},
MRREVIEWER = {Caihua\ Luo},
       DOI = {10.1007/s00209-019-02262-4},
       URL = {https://doi.org/10.1007/s00209-019-02262-4},
}

@article {van1,
    AUTHOR = {van Dijk, G.},
     TITLE = {Computation of certain induced characters of {$p$}-adic groups},
   JOURNAL = {Math. Ann.},
  FJOURNAL = {Mathematische Annalen},
    VOLUME = {199},
      YEAR = {1972},
     PAGES = {229--240},
      ISSN = {0025-5831,1432-1807},
   MRCLASS = {22E50},
  MRNUMBER = {338277},
MRREVIEWER = {Allan\ J.\ Silberger},
       DOI = {10.1007/BF01429876},
       URL = {https://doi.org/10.1007/BF01429876},
}

\end{document}